\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Kneser--Poulsen volume inequalities for d+4 balls},
  pdfauthor={Peiwei Wu and Qian Peng},pdfkeywords={Kneser--Poulsen conjecture, ball intersection, ball union, spherical wedge, power diagram}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb{R}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\cupvol}{F^{\cup}}
\newcommand{\capvol}{F^{\cap}}
\newcommand{\pos}[1]{\left(#1\right)_{+}}
\title{The Kneser--Poulsen volume inequalities\\ for \(d+4\) balls}
\author{Peiwei Wu\\
  \small\href{https://orcid.org/0009-0008-3096-1669}{ORCID 0009-0008-3096-1669}\\
  \small\strut
  \and
  Qian Peng\thanks{Corresponding author.}\\
  \small The University of Melbourne\\
  \small\href{https://orcid.org/0009-0009-2486-2485}{ORCID 0009-0009-2486-2485}}
\date{28 November 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that for at most \(d+4\) balls in Euclidean \(d\)-space, \(d\ge3\),
every expansion of the centers weakly increases the volume of the union and
weakly decreases the volume of the common intersection. The radii may differ.
This answers Open Problem 13 of Bezdek and L\'angi and includes the case of
eight balls in four dimensions. We show that the volume of a three-ball cut
by two affine half-spaces is convex in its squared radius. A circular-arc
overlap formula expresses this volume as a positive mixture of convex
functions. Slicing gives the same convexity for the walls in a
\((d+4)\)-dimensional power diagram. A second finite difference of the
Csik\'os variation formula then recovers the two \(d\)-dimensional
volume comparisons. The complete theorem is formally verified in Lean~4.
\end{abstract}

\section{The comparison}
Write \(B_d(x,r)\) for the closed Euclidean ball of radius \(r\). Given a
finite, nonempty labeled configuration \(x=(x_i)\) and
\(r=(r_i)\in[0,\infty)^N\), put
\[
 U_d(x,r)=\vol_d\!\left(\bigcup_{i=1}^N B_d(x_i,r_i)\right),
 \qquad
 I_d(x,r)=\vol_d\!\left(\bigcap_{i=1}^N B_d(x_i,r_i)\right).
\]
We call \(q\) an expansion of \(p\) if \(\lVert p_i-p_j\rVert\le
\lVert q_i-q_j\rVert\) for all \(i,j\).

\begin{theorem}\label{th:main}
Let \(d\ge3\) and \(1\le N\le d+4\). For every expansion \(p\to q\)
in \(\R^d\) and every \(r\in[0,\infty)^N\),
\[
 U_d(p,r)\le U_d(q,r),\qquad I_d(p,r)\ge I_d(q,r).
\]
\end{theorem}

Bezdek and Connelly proved both comparisons for \(N\le d+3\)
\cite[Corollary~4]{BC}, a range recalled in the survey by Bezdek, L\'angi,
and Nasz\'odi \cite[Corollary~2.9]{BLN}. Bezdek singled out \(N=d+4\) as
the next case in 2008 \cite[\S6]{B2008}. Bezdek and L\'angi asked for \(N=d+4\) in each
\(d\ge3\) \cite[\S3.3, Open Problem~13]{BL}. Gorbovickis proved the
union inequality for larger configurations under a hypothesis limiting
the number of other balls meeting any pair intersection in the initial
configuration \cite[Theorem~2.2]{G}. His argument uses higher
derivatives in a common shift of the squared radii. For \(N=d+4\),
all \(d+2\) other balls can meet a given pair intersection. Bezdek gives
further volume comparisons for uniform contractions of congruent balls
\cite{B2026}. Our earlier seven-ball proof \cite{WP} obtained the \(d=3\)
case by constructing a
five-dimensional motion. Here we use four extra dimensions and compare
second differences. The geometric input is a squared-radius convexity
property of volumes of clipped power-diagram walls.

\section{Two cuts of a three-ball}
For a measurable set \(K\subset\R^m\), write
\[
 W_K(s)=\vol_m\{x\in K:\lVert x\rVert^2\le s\},\qquad s\in\R.
\]
This definition gives zero for negative \(s\). Put \(t_+=\max(t,0)\).
Exact formulas for volumes of spherical wedges also occur in
sphere--mesh intersection algorithms \cite{SFP}. For the sign of a
second difference, a positive integral representation is convenient.

\begin{lemma}\label{lem:wedge}
If \(K\subset\R^3\) is an intersection of at most two closed affine
half-spaces, \(W_K\) is convex on \(\R\).
\end{lemma}

\begin{proof}
Two nonconstant inequalities can be written \(n_1\cdot x\ge a\) and
\(n_2\cdot x\ge b\) for unit inward normals with angle
\(\alpha\in[0,\pi]\). Rotate coordinates to put the normals in the
horizontal plane. Denote the resulting volume by \(W_\alpha(s)\).
For \(0<\beta<\pi\) define
\[
 T(\beta)=\frac{a^2+b^2-2ab\cos\beta}{\sin^2\beta}.
\]
We will prove
\begin{equation}\label{eq:wedge}
 W_\alpha(s)=W_\pi(s)+\frac{2}{3}
      \int_\alpha^\pi\pos{s-T(\beta)}^{3/2}\,d\beta .
\end{equation}
The values of the integrand at \(0,\pi\) are immaterial. For opposite
normals,
\[
 W_\pi(s)=\pi\int_{[a,-b]}\pos{s-z^2}\,dz,
\]
with integral zero if \(a>-b\). Thus both terms in \eqref{eq:wedge}
are convex in \(s\). For at most one inequality the same slice formula
applies with a half-line or the whole line. Constant inequalities either
leave the region unchanged or make it empty.

Fix a horizontal circle of radius \(\rho>0\) about the vertical axis.
Each constraint cuts an arc centered in the direction of its normal.
When \(|a|,|b|<\rho\), let their half-widths be
\(u=\arccos(a/\rho)\) and \(v=\arccos(b/\rho)\). Write
\(m=u+v\), \(n=|u-v|\), and \(f(t)=(m-t)_+-(n-t)_+\) for \(t\ge0\).
On the real line \(f(t)\) is the overlap length of two intervals with
these half-widths and center separation \(t\). On the circle, counting
the two possible translates, the angular overlap at separation
\(\alpha\in[0,\pi]\) is
\[
 L_\rho(\alpha)=f(\alpha)+f(2\pi-\alpha).
\]
Indeed, with the first arc represented on \([-u,u]\), the second arc
can meet it in positive length only from centers \(\alpha\) and
\(\alpha-2\pi\). Since \(n\le\min(m,2\pi-m)\), the piecewise-linear
formula gives
\begin{equation}\label{eq:angle}
 L_\rho(\alpha)-L_\rho(\pi)=
    \int_\alpha^\pi
    \mathbf{1}_{\{n<\beta<\min(m,2\pi-m)\}}\,d\beta .
\end{equation}
Taking cosines, the condition under the integral is
\[
 ab-\sqrt{\rho^2-a^2}\sqrt{\rho^2-b^2}
  <\rho^2\cos\beta<
 ab+\sqrt{\rho^2-a^2}\sqrt{\rho^2-b^2}.
\]
Squaring the equivalent absolute-value inequality and canceling gives
\(\rho^2>T(\beta)\). If either arc is empty or a full circle the
overlap is constant in \(\alpha\); the indicator of \(\rho^2>T(\beta)\) vanishes
because \(T(\beta)\ge\max(a^2,b^2)\). This last bound follows from
\(T=b^2+(b\cos\beta-a)^2/\sin^2\beta\) and its symmetric counterpart.
The exceptional radii at which an arc degenerates are null for radial
integration.

For \(s>0\) the ball gives each horizontal radius \(\rho\le\sqrt s\)
a vertical height \(2\sqrt{s-\rho^2}\). Multiply \eqref{eq:angle} by
\(\rho\) times this height and integrate. Tonelli's theorem applies
to the nonnegative indicator integrand. For each \(\beta\) the inner
integral, interpreted as zero when \(T(\beta)\ge s\), is
\[
 \int_{\sqrt{T(\beta)}}^{\sqrt s}2\rho\sqrt{s-\rho^2}\,d\rho
   =\tfrac23\pos{s-T(\beta)}^{3/2}.
\]
This proves \eqref{eq:wedge}, which also holds for \(s\le0\).
\end{proof}

\begin{lemma}\label{lem:wall}
If \(m\ge3\) and \(K\subset\R^m\) is cut out by at most \(m-1\)
closed affine half-spaces, then \(W_K\) is convex. The same holds for
a ball centered at any fixed point.
\end{lemma}
\begin{proof}
Translate the center to the origin. Set aside at most two of the
inequalities so that at most \(m-3\) remain. Take a three-dimensional
linear space \(E\) orthogonal to all the remaining normals. On a fiber
\(y+E\), \(y\in E^\perp\), the remaining inequalities are constant.
The fiber is empty or is cut out by the two inequalities set aside.
Its volume inside the ball is a function from Lemma~\ref{lem:wedge}
evaluated at \(s-\lVert y\rVert^2\). Integrating the convexity inequality
over \(E^\perp\) proves the claim.
\end{proof}

\section{A comparison of second differences}
We now prove Theorem~\ref{th:main}. For \(N=1\) both quantities are
translation invariant. Suppose \(N\ge2\) and first take positive radii.
Let \(G_p,G_q\) be the Gram matrices of the \(N-1\) differences from an
anchor in each configuration. For \(\varepsilon>0\) set
\[
 G_\varepsilon(t)=(1-t)G_p+tG_q+\varepsilon I,\qquad 0\le t\le1 .
\]
This matrix is positive definite throughout the closed interval. A
Cholesky factor \(R(t)\) satisfying \(R(t)^\mathsf{T}R(t)=G_\varepsilon(t)\)
varies smoothly since all pivots are positive. Use its columns and an
anchored zero as centers in \(\R^{N-1}\subset\R^D\), where \(D=d+4\).
The regularization adds \(\varepsilon\) to squared distances from the
anchor and \(2\varepsilon\) to squared distances between distinct
nonanchor labels. These increments are independent of time. Every
pairwise distance is therefore nondecreasing, and the centers are
affinely independent even if some original centers coincide. The
endpoints of this motion will tend to the prescribed distance data as
\(\varepsilon\downarrow0\).

For \(\sigma\ge0\) replace each radius by \(\sqrt{r_i^2+\sigma}\).
Write \(\cupvol(t,\sigma)\) and \(\capvol(t,\sigma)\) for the
resulting union and intersection volumes in \(\R^D\). On every
closed subinterval of \((0,1)\), the motion is smooth and the
centers pairwise distinct. Write \(d_{ij}(t)=\lVert c_i(t)-c_j(t)\rVert\).
The Csik\'os first variation \cite{Csi},
in its union and intersection forms \cite[Theorem~2]{BC}, reads
\begin{align}
 \partial_t\cupvol(t,\sigma)&=\sum_{i<j}d'_{ij}(t)
      W^{\rm near}_{ij}(t,\sigma),\label{eq:flux}\\
 -\partial_t\capvol(t,\sigma)&=\sum_{i<j}d'_{ij}(t)
      W^{\rm far}_{ij}(t,\sigma).\notag
\end{align}
Both \(W\)'s measure \((D-1)\)-dimensional volumes. To describe the
near wall, put \(\pi_i(x)=\lVert x-c_i(t)\rVert^2-r_i^2\) and take the
hyperplane \(H_{ij}=\{\pi_i=\pi_j\}\). In this hyperplane impose
\(\pi_i\le\pi_k\) for each \(k\ne i,j\), and clip by
\(\pi_i\le\sigma\). For the far wall reverse all the comparisons with the
other sites, retaining the same clipping inequality. Subtracting a
common \(\sigma\) from the powers preserves their order. Affine
independence guarantees that the comparison normals restricted to
\(H_{ij}\) are linearly independent: a dependence of the restrictions
would make a linear combination of \(c_k-c_i\), \(k\ne i,j\), a
multiple of \(c_j-c_i\). Thus the weak comparisons describe the closure
of the genuine common face. Clipping with a ball at tangency can
contribute zero wall volume.

For fixed \(t\), set \(s=\sigma+r_i^2-\operatorname{dist}(c_i(t),H_{ij})^2\).
The clip is empty for \(s<0\). For \(s\ge0\) it is the ball of squared
radius \(s\) in \(H_{ij}\) centered at the projection of \(c_i(t)\). Each wall
in \eqref{eq:flux} consequently has the form in Lemma~\ref{lem:wall}
up to a constant shift of its argument. The count needed there is
\[
 m=D-1=d+3,\qquad N-2\le d+2=m-1 .
\]
For \(h>0\) put \(\Delta_h^2F(t)=F(t,2h)-2F(t,h)+F(t,0)\). Apply
\eqref{eq:flux} at these three fixed shifts. Convexity of every wall
and nonnegativity of each speed \(d'_{ij}\) give
\[
 \frac{d}{dt}\Delta_h^2\cupvol(t)\ge0,\qquad
 \frac{d}{dt}\Delta_h^2\capvol(t)\le0 .
\]
The mean-value theorem compares any two interior times. Continuity of the
volumes extends both comparisons to \(t=0,1\).

\section{Return to the endpoint dimension}
First remove the Gram regularization at each fixed \(h>0\).
For \(b\in\{p,q\}\), the columns of \((G_b+\varepsilon I)^{1/2}\) and
an anchored zero have the same labeled squared distances as the
corresponding regularized endpoint. An ambient isometry therefore
maps one configuration to the other. The positive semidefinite square
root is continuous up to \(\varepsilon=0\).
The limiting centers are congruent to the original centers of \(b\)
embedded in \(\R^D\). At each of the three fixed squared-radius shifts,
the finite union and intersection volumes converge by dominated
convergence off the finitely many limiting spheres, inside a common
bounded ball. This proves the endpoint comparisons for the unregularized
configurations at each \(h\), before dividing by \(h^2\).

At an endpoint \(b\), use a rigid motion to place its centers in
\(\R^d\times\{0\}\subset\R^{d+4}\). Write \(M_b(x)\) for the maximum
over \(i\) of \(r_i^2-\lVert x-b_i\rVert^2\) in the union case and its
minimum in the intersection case. At fixed \(x\in\R^d\), the nonempty
normal sections are four-balls with a common center. The fiber of the
union or intersection has volume
\(\kappa_4\pos{M_b(x)+\sigma}^{2}\), where \(\kappa_4=\pi^2/2\).
For every real \(u\),
\[
 \frac{\pos{u+2h}^2-2\pos{u+h}^2+(u)_+^2}{h^2}
 \ \longrightarrow\ 2\mathbf{1}_{\{u\ge0\}}
 \quad (h\downarrow0).
\]
The quotient belongs to \([0,2]\), because the first derivative of
\(u\mapsto(u)_+^2\) is nondecreasing and 2-Lipschitz. For \(0<h\le1\)
its spatial support is contained in the fixed union of balls of squared
radii \(r_i^2+2\). Fubini's theorem and dominated convergence show that
\(h^{-2}\Delta_h^2 F\) tends at each endpoint to
\(\pi^2\vol_d\{x:M_b(x)\ge0\}\). The two endpoint comparisons yield
Theorem~\ref{th:main} for positive radii. For radii that can vanish,
apply this result to \(r_i+1/(k+1)\), \(k\ge0\), and let
\(k\to\infty\). The balls decrease to closed balls of radii \(r_i\).
Their common intersections do likewise, and finiteness of the label set
gives the same conclusion for their unions. Continuity from above
applies because the unions at \(k=0\) have finite volume.
This completes the proof.\hfill\(\square\)

\section*{Formal verification}
The accompanying Lean~4.19.0 development proves the statement of
Theorem~\ref{th:main} for the standard Euclidean Lebesgue measure.
In \texttt{DPlusFour.lean}, the declaration
\texttt{volume\_d\_plus\_four} takes a pairwise
distance comparison and nonnegative radii as inputs.
The code also gives the four-dimensional eight-ball specialization.
\texttt{WallTheorem.lean} proves clipped-ball convexity, including
affine offsets, degeneracies and both signs of the power-cell comparisons.

The formal proof of the first variation works in the general position
ensured by the Gram regularization. In coordinates centered at each
site the ball stays fixed and its power cell is clipped by moving
affine half-spaces. At a reference time, slice along the normal of one
face. Outside the other cutting planes and the sphere rim, the clipped
indicator is locally constant on the moving slice. Those exceptional
sets have zero wall measure. Fubini's theorem and dominated convergence
give the integral of the normal speed over the clipped face. Changing
one cut at a time gives the derivative of the whole cell. Pairing the
two contributions from a common wall cancels the terms involving the
rotation of the normal and leaves the derivative of the center distance.
Reversing the active inequality gives the far-cell sign.
The declaration \texttt{csikos\_power\_variation}
records this identity, with each ordered pair given half weight.
The \href{https://github.com/PEIWEIWU-AYS/kneser-poulsen-d-plus-four-balls/releases/tag/v1.0.0}{version 1.0.0 release}
contains the Lean sources, pinned dependencies and replay instructions.
The original preprint and proof are archived at
\href{https://doi.org/10.5281/zenodo.24623358}{doi:10.5281/zenodo.24623358}.

\paragraph{Author contributions and use of AI.}
Peiwei Wu and Qian Peng jointly directed the study, selected the
four-dimensional eight-ball question and its generalization, and
specified the scope of the volume comparisons and their formal
verification. They used OpenAI Codex to search the literature,
develop the reductions and proofs, implement and test the Lean
formalization, and draft and edit the manuscript.


\begin{thebibliography}{9}
\raggedright
\bibitem{B2008} K.~Bezdek, From the Kneser--Poulsen conjecture to
ball-polyhedra, \emph{European J. Combin.} \textbf{29} (2008), 1820--1830.
\href{https://doi.org/10.1016/j.ejc.2008.01.011}{doi:10.1016/j.ejc.2008.01.011}.
\bibitem{B2026} K.~Bezdek, Notes on uniform contractions of congruent
balls, arXiv preprint (2026).
\href{https://arxiv.org/abs/2602.15352v2}{arXiv:2602.15352v2}.
\bibitem{BC} K.~Bezdek and R.~Connelly, Pushing disks apart---the
Kneser--Poulsen conjecture in the plane, \emph{J. Reine Angew. Math.}
\textbf{553} (2002), 221--236.
\href{https://doi.org/10.1515/crll.2002.101}{doi:10.1515/crll.2002.101}.
\bibitem{BL} K.~Bezdek and Z.~L\'angi, \emph{Volumetric Discrete Geometry},
CRC Press, 2019, \S3.3, Open Problem~13.
\href{https://doi.org/10.1201/9780429274572-3}{Chapter DOI}.
\bibitem{BLN} K.~Bezdek, Z.~L\'angi, and M.~Nasz\'odi,
Selected topics from the theory of intersections of balls,
\emph{Discrete Appl. Math.} \textbf{382} (2026), 60--82.
\href{https://doi.org/10.1016/j.dam.2025.11.040}{doi:10.1016/j.dam.2025.11.040}.
\bibitem{Csi} B.~Csik\'os, On the volume of the union of balls,
\emph{Discrete Comput. Geom.} \textbf{20} (1998), 449--461.
\href{https://doi.org/10.1007/PL00009395}{doi:10.1007/PL00009395}.
\bibitem{G} I.~Gorbovickis, Kneser--Poulsen conjecture for a small
number of intersections, \emph{Contrib. Discrete Math.} \textbf{9}
(2014), no.~1, 1--10.
\href{https://doi.org/10.55016/ojs/cdm.v9i1.62082}{doi:10.55016/ojs/cdm.v9i1.62082}.
\bibitem{SFP} S.~Strobl, A.~Formella, and T.~P\"oschel, Exact calculation
of the overlap volume of spheres and mesh elements, \emph{J. Comput. Phys.}
\textbf{311} (2016), 158--172.
\href{https://doi.org/10.1016/j.jcp.2016.02.003}{doi:10.1016/j.jcp.2016.02.003}.
\bibitem{WP} P.~Wu and Q.~Peng, The Kneser--Poulsen volume inequalities
for seven balls in three dimensions, preprint and formalization (2026).
\href{https://doi.org/10.5281/zenodo.24622075}{doi:10.5281/zenodo.24622075}.
\end{thebibliography}
\end{document}